\documentclass[11pt,reqno]{amsart}
\usepackage{jaswal}
\RequirePackage{amsmath,amssymb,amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ZZ}[1]{\Z/#1\Z}
\newcommand{\Tf}{\ZZ{2}\times\ZZ{4}}

\begin{document}

\title[Torsion $\Z/2\Z\times\Z/4\Z$ and rank at least six]{Infinitely many elliptic curves with torsion
$\boldsymbol{\Z/2\Z\times\Z/4\Z}$ and rank at least six}
\author{Manvir Jaswal}
\address{Toronto, Canada}
\email{manvirjaswal@icloud.com}
\urladdr{https://manvirjaswal.github.io}
\date{November 28, 2026}
\subjclass[2020]{Primary 11G05; Secondary 14J27, 11G35}
\keywords{Elliptic curves, Mordell--Weil rank, torsion subgroup, specialization, elliptic surfaces, Diophantine triples}
\hypersetup{pdftitle={Infinitely many elliptic curves with torsion \unichar{"2124}/2\unichar{"2124} \unichar{"00D7} \unichar{"2124}/4\unichar{"2124} and rank at least six},pdfauthor={Manvir Jaswal}}

\begin{abstract}
We show that there are infinitely many elliptic curves over $\Q$ with torsion subgroup $\Tf$ and rank at least $6$,
answering the case $\Tf$ of Problem~2.6 in Dujella's list of open problems. The largest rank previously known to occur
infinitely often with this torsion was $5$, due to Eroshkin. The curves are fibers of a one-parameter family of
Dujella and Peral, which has rank $6$ over the function field of an elliptic curve of rank one. The heuristic of Park, Poonen, Voight and Wood predicts that only finitely many curves with this torsion have
rank greater than $5$.
\end{abstract}

\maketitle
\contents

\section{Introduction}\label{sec:intro}

By Mazur's theorem \cite{Mazur}, the torsion subgroup of an elliptic curve over $\Q$ is one of fifteen groups. For each
such group $T$ one asks how large the rank of a curve with $E(\Q)_\tors\cong T$ can be, and which ranks occur
infinitely often. Dujella maintains tables of the records
\cite{DujTors,DujGeneric}: for each $T$, the largest known rank of a single curve, the largest known rank of a curve
over $\Q(t)$, and the largest known rank that occurs for infinitely many curves. Dujella's list of open problems
\cite[Problem~2.6]{Dopen} asks:
\begin{quote}
``Are there infinitely many elliptic curves over $\Q$ with torsion group $\Z/2\Z\times\Z/4\Z$ (respectively $\Z/6\Z$)
and rank $\ge 6$?''
\end{quote}
For $\Tf$ we show that there are (\cref{thm:main}). The case $\Z/6\Z$ remains open.

The elliptic curves over $\Q$ whose torsion subgroup contains $\Tf$ are, up to isomorphism, those of the form
\[
E_{a,b}\colon\ y^2=x(x+a^2)(x+b^2),\qquad a,b\in\Q,\ ab(a^2-b^2)\neq0
\]
(see \cite[Theorem~5.3]{BekkerZarhin}, and \cite[\S 6.7]{DP21} for torsion exactly $\Tf$). On $E_{a,b}$ the points $(0,0)$, $(-a^2,0)$, $(-b^2,0)$ have
order $2$, and $(ab,ab(a+b))$ has order $4$, with double $(0,0)$. Over $\Q(t)$, Lecacheux \cite[Th\'eor\`eme~9]{Lecacheux}, Elkies
\cite{Elkies07} and Eroshkin (see \cite{DP14}) constructed families of rank at least $3$, and Dujella and Peral
\cite{DP14} one of rank exactly $4$, still the largest rank over $\Q(t)$ in Dujella's table.
As of November 28, 2026 the largest known rank of a curve over $\Q$ with this torsion is $10$, for a curve of Singh
(see \cite{DujZ2Z4}), after curves of rank $9$ of Dujella and Peral \cite{DP14,DP21} and of Klagsbrun.

Families over an elliptic curve of positive rank go back to N\'eron: his curves of rank at least $11$ are the fibers
of such a family (see \cite[Lecture~I]{Elkies07}). With prescribed torsion they were used by Atkin and Morain \cite{AtkinMorain}
for the torsion $\Z/2\Z\times\Z/8\Z$, by Lecacheux and by Rabarison (see \cite[\S 5.4]{DP15}) and by Elkies \cite[Lecture~III]{Elkies07}. In this way Dujella and Peral
obtained infinitely many curves of rank at least $3$ with torsion $\Z/8\Z$ and with torsion $\Z/2\Z\times\Z/6\Z$
\cite[\S\S 5.4, 6.6]{DP15}. Dujella, Kazalicki and Peral gave further such families for $\Z/2\Z\times\Z/6\Z$
\cite[\S 9]{DKP21}. With no torsion prescribed, Elkies \cite[Lectures~II and~III]{Elkies07}, \cite{Elkies26} showed that pairs of quadratic base changes of an elliptic K3 surface of Mordell--Weil rank
$17$ give a family of rank at least $19$ over an elliptic curve of positive rank, and hence infinitely many curves
of rank at least $19$. The author's preprint \cite{Jaswal} uses the same mechanism for the torsion $\Z/2\Z\times\Z/6\Z$.

For $\Z/4\Z$, Dujella and Peral made explicit a remark of Elkies \cite[Lecture~II, p.~9]{Elkies07}: pairs of quadratic sections of his elliptic K3 surface with torsion $\Z/4\Z$ and Mordell--Weil rank $4$ give several infinite families of rank at least $6$ parametrized by elliptic curves of positive rank \cite[\S 4]{DP21}. Elkies obtained the torsion $\Tf$, as here, by a quadratic base change of a curve with torsion
$\Z/4\Z$ \cite[Lecture~II]{Elkies07}, and rank at least $4$ for an infinite family by a quadratic base change over an
elliptic curve of positive rank \cite[Lecture~III, p.~13]{Elkies07}. Before this paper, the largest rank known to occur
infinitely often with torsion $\Tf$ was $5$, due to Eroshkin (see \cite{DujGeneric}).

\begin{theorem}\label{thm:main}
There are infinitely many elliptic curves $E$ over $\Q$ with $E(\Q)_\tors\cong\Tf$ and $\rank E(\Q)\ge 6$. Among them
there are infinitely many distinct $j$-invariants.
\end{theorem}

\cref{thm:main} bears on the heuristic of Park, Poonen, Voight and Wood \cite{PPVW}, which suggests that ranks
of elliptic curves over $\Q$ are bounded. Adapted to prescribed torsion as in \cite[\S 8.3]{PPVW}, the argument of \cite[Theorem~7.3.3]{PPVW} predicts that if the number of
curves with torsion $T$ and height at most $H$ is of order $H^{1/d}$, as Harron and Snowden prove
\cite[Theorem~1.1 and \S 1.2]{HarronSnowden}, then only finitely many of them have rank greater than $1+24/d$. This
suggests that $b_T\le 1+\lfloor 24/d\rfloor$, where $b_T=\limsup\{\rank E(\Q): E(\Q)_\tors\cong T\}$ in the notation of \cite{PPVW}. The table of \cite[\S 8.3]{PPVW} lists this bound next to the known lower bound for $b_T$, the largest rank
known to occur infinitely often. Dujella and Peral noted that the two bounds coincide for $\Tf$ and for $\Z/6\Z$,
$\Z/8\Z$ and $\Z/2\Z\times\Z/6\Z$ \cite{DP19,DP21}. For $T=\Tf$ one has $d=6$, and the bound is $5$, which \cref{thm:main} exceeds
infinitely often.

Our curves are parametrized by the rational points of a curve of genus one and rank one. By N\'eron's count of points
of bounded height \cite[Ch.~III, Th\'eor\`eme~4 and Corollaire~2]{Neron52}, there are $(\log H)^{1/2+o(1)}$ of them
with height at most $H$ (\cref{rem:height}). As Elkies pointed out (see \cite[Remark~1.1.3]{PPVW}), the model would
have to be refined to predict the rank distribution in parametric families of high generic rank such as ours.
Dujella, Kazalicki and Peral had suggested, from root numbers in families of rank $3$, that the heuristic needs some
adjustment for $\Z/8\Z$ and $\Z/2\Z\times\Z/6\Z$ \cite{DKP21}; for $\Z/2\Z\times\Z/6\Z$, where the table of
\cite[\S 8.3]{PPVW} lists the rank bound $3$, the author's preprint \cite{Jaswal} gives a family of rank at least $4$.

\subsection*{The idea} For an elliptic curve $E$ over $\Q(m)$ and $q\in\Q(m)^\times$ not a square, the rank of $E$
over $\Q(m)(\sqrt q)$ is the sum of the ranks over $\Q(m)$ of $E$ and of its quadratic twist $E^q$. Over
$\Q(m)(\sqrt{q_1},\sqrt{q_2})$ three twists contribute, by $q_1$, $q_2$ and $q_1q_2$, and when $q_1$ and $q_2$ are
quadratic in $m$ this field is in general the function field of a curve of genus one. Three twists of rank one then
raise the rank by $3$ over a base of genus one, which may have infinitely many rational points. In using twists we
follow Dujella and Peral, who raised the rank of a curve with torsion $\Z/4\Z$ over a rational function field to $6$
in this way \cite[\S 4]{DP24}; there each new point amounts to a square condition, and two such conditions with a common factor hold together over a
curve of genus zero.

The curves of \cref{thm:main} are fibers of the following family. Let
\begin{equation}\label{eq:ab}
a=7(m-99)(m+1)(m-11)(m+9),\qquad b=-7(m+99)(m-1)(m+11)(m-9),
\end{equation}
and let
\begin{equation}\label{eq:X}
X\colon\ y^2=x(x+a^2)(x+b^2)
\end{equation}
over $\Q(m)$. Its fiber $X_{m_0}$ at
$m_0\in\Q$ is the curve $E_{a(m_0),b(m_0)}$, an elliptic curve with torsion
containing $\Tf$ unless $m_0\in\{0,\pm1,\pm9,\pm11,\pm99\}$ (\cref{sec:family}). The family $X$ is the one-parameter family of Dujella and Peral \cite[\S 7.2]{DP21} with their parameter $\tau=1/7$, written in other coordinates (\cref{lem:dp}). On it they found a curve of rank $9$ and seven curves of
rank $8$. We show in \cref{prop:rank3} that the rank of $X$
over $\Q(m)$ is exactly $3$.

Since $a(-m)=-b(m)$ and $b(-m)=-a(m)$, $X$ is the base change by $n=m^2$ of an elliptic K3 surface $Y$ over $\Q(n)$
(\cref{lem:Y}), and a twist of $Y$ by a polynomial linear in $n$ becomes a twist of $X$ by one quadratic in $m$.
Nagao's averages of traces of Frobenius \cite{Nagao} suggest positive rank for the twists of $X$ by
$q_1=5(3m^2+242)$ and $q_2=5(2m^2+243)$ (\cref{sec:twists}), and the twist by $q_1q_2$ has positive rank too. Let $C$
be the affine curve
\begin{equation}\label{eq:C}
C\colon\quad u^2=5(3m^2+242),\qquad v^2=5(2m^2+243)
\end{equation}
in the coordinates $(m,u,v)$. Its function field is $\Q(C)=\Q(m)(\sqrt{q_1},\sqrt{q_2})$, and for $c\in C(\Q)$ we
write $m(c)$ for its coordinate $m$. Three points $P_1,P_2,P_3$ of $X$ are defined over $\Q(m)$, and three more,
$P_4,P_5,P_6$, over $\Q(C)$ (\cref{lem:sections} and \cref{prop:points}).

\begin{theorem}\label{thm:precise}
\begin{enumerate}[(a)]
\item The smooth projective model $\overline C$ of $C$ has genus one and infinitely many rational points. It is
isomorphic over $\Q$ to the elliptic curve
\[
E_C\colon y^2=x^3+x^2-137620x-10504000,
\]
of conductor $9240$ and rank one, and $C(\Q)=\overline C(\Q)$.
\item The six points $P_1,\dots,P_6\in X(\Q(C))$ of \cref{prop:points} are linearly independent, and
$\rank X(\Q(C))=6$.
\item At every $c\in C(\Q)$ except the sixteen points $(\pm1,\pm35,\pm35)$ and $(\pm99,\pm385,\pm315)$ the fiber
$X_{m(c)}$ is an elliptic curve with torsion subgroup containing $\Tf$. For all but finitely many $c\in C(\Q)$ the
torsion subgroup of $X_{m(c)}(\Q)$ is $\Tf$ and the rank of $X_{m(c)}(\Q)$ is at least $6$.
\end{enumerate}
\end{theorem}

For example, $c_0=(7401/2399,\ 88235/2399,\ 86835/2399)\in C(\Q)$ gives, after scaling, the curve $E_{a_0,b_0}$ with
$(a_0,b_0)=(7037226227200,\ 3329722383911)$, which has torsion $\Tf$ and rank exactly $6$
(\cref{prop:indep} and \cref{sec:proof}).

To prove that the six points are independent, we specialize them at $c_0$ and reduce modulo six primes at which $3$
divides the number of points of the reduced curve and the $3$-primary part of its group of points is cyclic. Each
reduction gives a homomorphism to $\ZZ3$ that kills the torsion, whose order is prime to $3$, and the six
homomorphisms take the six points to a matrix that is invertible modulo $3$ (\cref{prop:indep}). The upper bound
$\rank X(\Q(C))\le6$ comes from the injectivity criterion of Gusi\'c and Tadi\'c \cite[Theorem~1.1]{GusicTadic} and $2$-Selmer groups of single fibers of $X$ and of its twists by $q_2$ and $q_1q_2$, which bound the rank of $X$ over
$\Q(m)$ by $3$ and those of these two twists by $1$; the map $m\mapsto99/m$ carries the twist by $q_2$ to the twist by $q_1$ (\cref{prop:rank3,prop:rank6}). Over the other curves of genus one that Nagao's averages suggest, $X$ has rank
exactly $5$ (\cref{sec:conic}).

By Silverman's specialization theorem \cite[Theorem~C]{Silverman83}, the six points stay independent at all but
finitely many points of $C(\Q)$, and by Faltings' theorem \cite{Faltings} the torsion subgroup is $\Tf$ at all but
finitely many (\cref{thm:precise}(c)). \cref{prop:cong} gives an explicit infinite set of such points: at $c_0$ the
torsion is seen at the prime $13$ and the independence modulo the six primes, and both hold at every point of $C(\Q)$
congruent to $c_0$ to sufficient order at these seven primes. The curves have infinitely many $j$-invariants because
$j$ is nonconstant on $C$.

In \cref{sec:second} we give a second family with torsion $\Tf$ and rank at least $6$, from the same model of Dujella
and Peral, over a curve of genus one and rank two. It gives $(\log H)^{1+o(1)}$ curves of height at most $H$
(\cref{rem:height}).

The numbered results are formalized in Lean~4 with \mbox{Mathlib}~\cite{Lean}, with theorems of other authors taken as hypotheses; see \cref{sec:computations}.

\section{The family of Dujella and Peral}\label{sec:family}

Dujella and Peral \cite[\S 6.7]{DP21} consider the curves $y^2=(\xi x+1)(1-x/\xi)(\zeta x+1)$ induced by the
Diophantine triples $\{\xi,-1/\xi,\zeta\}$ with $\xi=(\alpha\tau+1)/(\tau-\alpha)$ and
$\zeta=4\alpha\tau/\bigl((\alpha\tau+1)(\tau-\alpha)\bigr)$. After a change of coordinates these are
\begin{equation}\label{eq:DP}
y^2=x\bigl(x+(A_+B_+)^2\bigr)\bigl(x+(A_-B_-)^2\bigr),\qquad A_\pm=\tau\pm\alpha,\ B_\pm=1\pm\alpha\tau,
\end{equation}
which, multiplied out, is their model \cite[(13)]{DP21} and \cite[(5)]{DP14}:
\begin{multline*}
y^2=x^3+2(\alpha^2+\tau^2+4\alpha^2\tau^2+\alpha^4\tau^2+\alpha^2\tau^4)x^2\\
+(\tau+\alpha)^2(\alpha\tau-1)^2(\tau-\alpha)^2(\alpha\tau+1)^2x.
\end{multline*}
The model goes back
to Dujella's study of the curves induced by Diophantine triples \cite[\S 4]{Duj07}, where it is used at $\alpha=2$.
Asking that $x=(\tau+\alpha)^2(\alpha\tau-1)(\alpha\tau+1)$, respectively $x=(\tau+\alpha)(\alpha\tau-1)^2(\tau-\alpha)$,
be the abscissa of a point leads to their conditions, because at these divisors of the coefficient of $x$ the right side
of \eqref{eq:DP} is a square times $\tau^2+\alpha^2+2$, respectively $\alpha^2\tau^2+2\alpha^2+1$:
\[
\tau^2+\alpha^2+2=\square\quad\text{\cite[(14)]{DP21}},\qquad\qquad \alpha^2\tau^2+2\alpha^2+1=\square\quad\text{\cite[(16)]{DP21}}.
\]
At $\alpha=7$ the second condition reads $49\tau^2+99=\square$, and $\tau=(99-m^2)/(14m)$ gives
$49\tau^2+99=\bigl((m^2+99)/(2m)\bigr)^2$. Then
\[
\begin{aligned}
14m\,A_+&=-(m-99)(m+1), & 14m\,B_+&=-7(m-11)(m+9),\\
14m\,A_-&=-(m+99)(m-1), & 14m\,B_-&=7(m+11)(m-9),
\end{aligned}
\]
so that $a=(14m)^2A_+B_+$ and $b=(14m)^2A_-B_-$ in \eqref{eq:ab}, and $X$ is \eqref{eq:DP} at $\alpha=7$, $\tau=(99-m^2)/(14m)$
after the substitution $x\mapsto(14m)^4x$. One has
\[
a-b=14(m^4-2m^2+9801),\qquad a+b=-1400\,m(m^2-99),
\]
so $ab(a^2-b^2)$ vanishes at $m_0\in\Q$ only for $m_0\in\{0,\pm1,\pm9,\pm11,\pm99\}$. The family of
\cite[\S 7.2]{DP21} uses the first condition instead: writing
\[
\tau^2+\alpha^2+2=\bigl((\tau^2+1)/\tau+(\alpha-1/\tau)t\bigr)^2
\]
gives $\alpha=(t^2-2(\tau^2+1)t+1)/(\tau(t^2-1))$, and they take $\tau=1/7$, so that
\[
\alpha_t:=(49t^2-100t+49)/(7(t^2-1)).
\]

\needspace{4\baselineskip}
\begin{lemma}\label{lem:dp}
Let $m=(t+1)/(t-1)$. Then
\[
a=\frac{112\,t(5t-4)(5t-6)(49t-50)}{(t-1)^4},\qquad b=\frac{112\,(4t-5)(6t-5)(50t-49)}{(t-1)^4},
\]
and $A_+B_+(\alpha_t,\tfrac17)=4a'/(343(t^2-1)^2)$, $A_-B_-(\alpha_t,\tfrac17)=-4b'/(343(t^2-1)^2)$, where
$a'=t(5t-4)(5t-6)(49t-50)$ and $b'=(4t-5)(6t-5)(50t-49)$. Hence $a=\rho\cdot A_+B_+(\alpha_t,\tfrac17)$ and
$b=-\rho\cdot A_-B_-(\alpha_t,\tfrac17)$ with $\rho=(98(t+1)/(t-1))^2$, and $(x,y)\mapsto(\rho^2x,\rho^3y)$ is an
isomorphism over $\Q(t)=\Q(m)$ from the curve \eqref{eq:DP} at $(\alpha_t,1/7)$, the family of \cite[\S 7.2]{DP21}, to
$X$.
\end{lemma}

\begin{proof}
These are identities in $\Q(t)$. A curve $y^2=x(x+r^2)(x+s^2)$ depends only on $r^2$ and $s^2$, and scaling both by
$\rho^2$ is the substitution $x\mapsto\rho^2x$.
\end{proof}

\cref{lem:dp} reflects a symmetry of \eqref{eq:DP}. Write $\sigma_1=\tau^2+\alpha^2+2$ and $\sigma_2={\alpha^2\tau^2+2\alpha^2+1}$ for the
expressions in the two conditions. The map $\psi(\alpha,\tau)=(1/\tau,\alpha)$ satisfies $(A_+B_+)\circ\psi=A_+B_+/\tau^2$,
$(A_-B_-)\circ\psi=-A_-B_-/\tau^2$ and $\sigma_2\circ\psi=\sigma_1/\tau^2$. Hence $\psi$ preserves \eqref{eq:DP} up to $x\mapsto\tau^4x$ and maps
the points where the first condition holds to points where the second holds. It maps the line $\tau=1/7$ onto the
line $\alpha=7$, and the substitution $m=(t+1)/(t-1)$ of \cref{lem:dp} gives $(99-m^2)/(14m)=\alpha_t$. At $\tau=1/7$ the coefficient of $x$ in their model, with
$\alpha=(t^2-2(\tau^2+1)t+1)/(\tau(t^2-1))$, splits into linear factors in $t$ \cite[\S 7.2]{DP21}. Under $\psi$ this is
the fact that $2(\alpha^2+1)=100$ is a square at $\alpha=7$. Their curve of
rank~$9$ at $t=900/781$ is the fiber of $X$ at $m=1681/119$, and their curves of rank~$8$ at
$t=201/170,\,245/138,\,-800/459,\,1610/1417,\,1955/1754,\,2254/2215,\,2301/1670$ are the fibers at
$m=371/31,\,383/107,\,341/1259,\,3027/193,\,3709/201,\,4469/39,\,3971/631$.

The torsion points of $X$ over $\Q(m)$ include $(0,0)$, $(-a^2,0)$, $(-b^2,0)$ and the point $(ab,\,ab(a{+}b))$ of
order~$4$, with double $(0,0)$. The next lemma gives three points of infinite order.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:sections}
The points $P_1,P_2,P_3$ with the following coordinates lie in $X(\Q(m))$:
\begin{align*}
x(P_1)&=-49(m-1)^2(m-11)^2(m+9)^2(m+99)^2,\\
x(P_1)+a^2&=-19208\,m(m^2-99)(m-11)^2(m+9)^2,\\
x(P_1)+b^2&=392\,m(m^2-99)(m-1)^2(m+99)^2,\\
y(P_1)&=-19208\,m(m^2-99)(m-1)^2(m-11)^2(m+9)^2(m+99)^2;\displaybreak[0]\\[4pt]
x(P_2)&=49(m-99)(m-1)(m+1)(m+99)(m-9)^2(m+11)^2,\\
x(P_2)+a^2&=98(m-99)(m+1)(m^2-99)(m^2+99)^2,\\
x(P_2)+b^2&=98(m-1)(m+99)(m^2-99)(m-9)^2(m+11)^2,\\
y(P_2)&=-686\,(m-99)(m-1)(m+1)(m+99)(m^2-99)\\&\qquad\cdot(m^2+99)(m-9)^2(m+11)^2;\displaybreak[0]\\[4pt]
x(P_3)&=-49(m-11)(m-9)(m+1)(m+99)(m+9)^2(m+11)^2,\\
x(P_3)+a^2&=-3920\,m(m-11)(m+1)(m+9)^2(2m-33)^2,\\
x(P_3)+b^2&=3920\,m(m-9)(m+99)(m-6)^2(m+11)^2,\\
y(P_3)&=27440\,m(m-6)(m-9)(m-11)(m+1)(m+99)\\&\qquad\cdot(2m-33)(m+9)^2(m+11)^2.
\end{align*}
\end{lemma}

\begin{proof}
In each case the product $x(x+a^2)(x+b^2)$ of the displayed factorizations is $y^2$; for instance
$(-49)(-19208)\cdot392=19208^2$.
\end{proof}

In the notation above, at $\alpha=7$, $x(P_1)=-(14m)^4\bigl((\tau-\alpha)(1+\alpha\tau)\bigr)^2$ and
$x(P_2)=(14m)^4(\tau+\alpha)(\alpha\tau-1)^2(\tau-\alpha)$. Thus $P_1$ is the point that every curve of the model
carries, the image of the point $(0,1)$ of $y^2=(\xi x+1)(1-x/\xi)(\zeta x+1)$ \cite[\S 6.7]{DP21} (the point $P$ of
\cite[\S 4]{Duj07}). The point $P_2$ is the one whose
existence is the second condition of Dujella and Peral. The point $P_3$ comes from the splitting of $B_+$ and $B_-$ on the
line $\alpha=7$, where $\alpha^2+1=2\cdot5^2$: the coordinate $x(P_3)=(14m)^2B_+B_-\,(m+1)(m+9)(m+11)(m+99)$ involves
the linear factors $m+9$ of $14mB_+$ and $m+11$ of $14mB_-$.

For a curve $y^2=(x-e_1)(x-e_2)(x-e_3)$ with rational $e_1,e_2,e_3$ let
\begin{equation}\label{eq:kappa}
\kappa\colon E(\Q)\to(\Q^\times/\Q^{\times2})^2,\qquad P\mapsto\bigl(x(P)-e_1,\,x(P)-e_2\bigr),
\end{equation}
with the usual values at the points of order $2$. This is the $2$-descent homomorphism, with kernel $2E(\Q)$
\cite[Proposition~X.1.4]{SilvermanAEC}. The torsion of the fibers is controlled by the following criterion, whose proof follows that of
\cite[Main Theorem~1]{Ono}.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:tors}
Let $a,b\in\Q$ with $ab(a^2-b^2)\neq0$. If neither $ab$ nor $-ab$ is a square, then $E_{a,b}(\Q)_\tors\cong\Tf$.
\end{lemma}

\begin{proof}
By Mazur's theorem \cite{Mazur} the only larger possibility is $\Z/2\Z\times\Z/8\Z$, which needs a point of order $8$, that is, a half of a point of order $4$.
On $E_{a,b}$ the points of order $4$ are the halves of the points of order $2$. The map $\kappa$ of
\eqref{eq:kappa} (with $e_1=0$) has first component $x$ and kills $2E_{a,b}(\Q)$. The points $(-a^2,0)$ and $(-b^2,0)$
have no rational halves, since there the first component of $\kappa$ is $-a^2$ or $-b^2$, which is negative and so not a square. The halves of $(0,0)$ are the points $(ab,\pm ab(a+b))$ and $(-ab,\pm ab(a-b))$, at which the first component
of $\kappa$ is $ab$ or $-ab$. A half of such a point exists only if this component is a square, and therefore $\Z/2\Z\times\Z/8\Z$ requires $ab$ or $-ab$ to be a square.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rank3}
$\rank X(\Q(m))=3$, and $P_1,P_2,P_3$ are linearly independent.
\end{proposition}

\begin{proof}
\emph{Lower bound.} At $m=37/5$ the fiber is $E_{a,b}$ with $a=198746352/625$ and $b=87707648/625$. With $(e_1,e_2,e_3)=(0,-a^2,-b^2)$ in \eqref{eq:kappa}, in squarefree representatives
\[
\begin{aligned}
\kappa(P_1)&=(-1,\ 5\cdot7\cdot37\cdot79), & \kappa(P_2)&=(-2\cdot3\cdot19\cdot229,\ 3\cdot79\cdot229),\\
\kappa(P_3)&=(-2\cdot3\cdot19,\ 3\cdot7\cdot37), & \kappa(-a^2,0)&=(-1,\ 5\cdot7\cdot37\cdot79\cdot20233),
\end{aligned}
\]
\[
\kappa(0,0)=(1,1),\qquad \kappa(ab,ab(a+b))=(3\cdot19\cdot23\cdot41\cdot229,\ 3\cdot5\cdot37\cdot41\cdot79\cdot229).
\]
These five nontrivial vectors are independent: $20233$ occurs only in $\kappa(-a^2,0)$, $23$ only in
$\kappa(ab,ab(a+b))$, then $229$ only in $\kappa(P_2)$, and $2$ only in $\kappa(P_3)$. The fiber has torsion
$\Tf=\langle(-a^2,0),(ab,ab(a+b))\rangle$ by \cref{lem:tors}, since $ab$ has squarefree part
$3\cdot19\cdot23\cdot41\cdot229$ (the first entry of $\kappa(ab,ab(a+b))$) while $-ab<0$. Hence $\kappa$ maps the torsion
subgroup onto $\langle\kappa(-a^2,0),\kappa(ab,ab(a+b))\rangle$. Suppose that $\sum n_iP_i$ is a torsion point with
$n_i\in\Z$ not all zero. A point whose double is a torsion point is itself one, so we may halve the $n_i$ until one of
them is odd, and then the image of $\sum n_iP_i$ gives a relation among the five vectors. The specialized
points are therefore independent, and so are $P_1,P_2,P_3$, since specialization at a smooth fiber is a homomorphism.

\emph{Upper bound.} We use the criterion of Gusi\'c and Tadi\'c \cite[Theorem~1.1]{GusicTadic}: for a nonconstant
curve $y^2=(x-e_1)(x-e_2)(x-e_3)$ with $e_i\in\Z[m]$ and $m_0\in\Q$ with nonsingular fiber, if $g(m_0)$ is not a square
for any nonconstant squarefree divisor $g\in\Z[m]$ of $(e_1-e_2)(e_1-e_3)$, of $(e_2-e_1)(e_2-e_3)$ or of
$(e_3-e_1)(e_3-e_2)$, then specialization at $m_0$ is injective. For $X$, whose $j$-invariant is not constant, $(e_1,e_2,e_3)=(0,-a^2,-b^2)$, and these
products are $a^2b^2$, $a^2(a^2-b^2)$ and $-b^2(a^2-b^2)$. Their nonconstant squarefree divisors are, up to sign,
products of distinct factors among the eight linear factors of $ab$ and the three polynomials $m$, $m^2-99$ and
$m^4-2m^2+9801$, times a
squarefree divisor of the content. The content is $7^4$ for $a^2b^2$ and $2^4\cdot5^2\cdot7^4$ for the other two products.
At $m=14/3$ these eleven factors have the squarefree parts in the column $m=14/3$ of \cref{tab:gt}. These and $-1$, $2$, $5$,
$7$ are independent in $\Q^\times/\Q^{\times2}$, so no such divisor takes a square value at $14/3$. The fiber at
$14/3$ is isomorphic to $E_{3747769,\,2090231}$, where $3747769=17\cdot19\cdot41\cdot283$ and
$2090231=11\cdot13\cdot47\cdot311$. It has full rational $2$-torsion and a $2$-Selmer group of dimension $5$
(computed with \texttt{mwrank}~\cite{CremonaBook}), so its rank is at most $3$; hence
$\rank X(\Q(m))\le3$.
\end{proof}

\begin{table}[ht]
\caption{Squarefree parts of the irreducible factors at $m=14/3$ and $m=50/3$}\label{tab:gt}
\centering
\begin{tabular}{lrr}
\toprule
Factor & $m=14/3$ & $m=50/3$\\
\midrule
$m-99$ & $-3\cdot283$ & $-3\cdot13\cdot19$\\
$m+1$ & $3\cdot17$ & $3\cdot53$\\
$m-11$ & $-3\cdot19$ & $3\cdot17$\\
$m+9$ & $3\cdot41$ & $3\cdot7\cdot11$\\
$m+99$ & $3\cdot311$ & $3\cdot347$\\
$m-1$ & $3\cdot11$ & $3\cdot47$\\
$m+11$ & $3\cdot47$ & $3\cdot83$\\
$m-9$ & $-3\cdot13$ & $3\cdot23$\\
$m$ & $2\cdot3\cdot7$ & $2\cdot3$\\
$m^2-99$ & $-5\cdot139$ & $1609$\\
$m^4-2m^2+9801$ & $73\cdot11353$ & $113\cdot241\cdot257$\\
\midrule
$3m^2+242$ &  & $2\cdot3\cdot1613$\\
$2m^2+243$ &  & $7187$\\
\bottomrule
\end{tabular}
\end{table}

\section{A K3 surface and three of its twists}\label{sec:twists}

The family $X$ is a base change of an elliptic K3 surface $Y$, and quadratic twists of $Y$ are the source of its
further points: a point on such a twist becomes a point of $X$ over any extension of $\Q(m)$ in which the twisting
polynomial is a square. We give points on three twists in \cref{lem:twists}, and over the function field of the curve $C$
of \cref{sec:C} they become the points $P_4$, $P_5$ and $P_6$ of \cref{prop:points}.

Write $n=m^2$. Since $a(-m)=-b(m)$ and $b(-m)=-a(m)$, the polynomials
\[
\begin{aligned}
S&:=a^2+b^2=98\,(n^4+9996n^3-1960394n^2+97970796n+96059601),\\
w&:=ab=-49(n-1)(n-81)(n-121)(n-9801)
\end{aligned}
\]
lie in $\Q[n]$, and $X$ is the base change to $\Q(m)$ of
\begin{equation}\label{eq:Y}
Y\colon\ y^2=x(x^2+Sx+w^2)
\end{equation}
over $\Q(n)$. For $q\in\Q(n)^\times$ write $Y^q\colon y^2=x(x^2+qSx+q^2w^2)$ for the quadratic twist of $Y$ by $q$.
If $K\supseteq\Q(n)$ is a field containing a square root $\sqrt q$ of $q$, a point $(x,y)\in Y^q(K)$ gives the point
$(x/q,\,y/(q\sqrt q))\in Y(K)$.

\begin{lemma}\label{lem:Y}
\begin{enumerate}[(a)]
\item $S-2w=(a-b)^2=196(n^2-2n+9801)^2$ and $S+2w=(a+b)^2=1960000\,n(n-99)^2$. The point $(-w,\,w(a-b))\in Y(\Q(n))$
has order $4$, with double $(0,0)$.
\item The discriminant $\Delta=16w^4(S^2-4w^2)$ of \eqref{eq:Y} is a constant times
\[
(n-1)^4(n-81)^4(n-121)^4(n-9801)^4\,n\,(n-99)^2(n^2-2n+9801)^2.
\] The singular fibers of $Y$ are of type $I_4$ at
$n=1,81,121,9801$, of type $I_2$ at $n=99$ and at the two roots of $n^2-2n+9801$, and of type $I_1$ at $n=0$ and
$n=\infty$; their Euler numbers sum to $24$, and $Y$ is a relatively minimal elliptic K3 surface.
\item $S(9801/n)=(99/n)^4S(n)$ and $w(9801/n)=(99/n)^4w(n)$, so $n\mapsto9801/n$ lifts to an automorphism of $Y$.
\end{enumerate}
\end{lemma}

\begin{proof}
Parts (a) and (c) are polynomial identities, and $x=-w$ gives $x(x^2+Sx+w^2)=w^2(S-2w)$; doubling $(-w,w(a-b))$ gives $x=0$.
(b) The coefficients $S$ and $w^2$ of $x^2$ and $x$ have degrees $4$ and $8$ in $n$, so the
substitution $n=1/s$, $x=x'/s^4$, $y=y'/s^6$ gives the equation $y'^2=x'\bigl(x'^2+s^4S(1/s)x'+s^8w(1/s)^2\bigr)$ with
coefficients in $\Q[s]$ and discriminant $s^{24}\Delta(1/s)$. Since $\Delta$ has degree $23$, this discriminant vanishes
to order $1$ at $s=0$, so the fiber at $\infty$ is of type $I_1$ and contributes $1$ to the Euler number. At a zero of $w$, where $S=(a-b)^2\neq0$, the fiber is multiplicative of type $I_4$, and at the zeros
of $S^2-4w^2=(a-b)^2(a+b)^2$ of multiplicity $2$ and $1$, where the invariant $c_4=16(S^2-3w^2)$ of \eqref{eq:Y} is $16w^2\neq0$, it is of type $I_2$ and $I_1$
respectively \cite[Table~(IV.3.1)]{Miranda}. A relatively minimal elliptic surface over $\PP^1$ with a section and Euler number $24$ is a
K3 surface \cite[(III.4.2)--(III.4.6)]{Miranda}.
\end{proof}

The twists we use were found with averages of traces of Frobenius. For a twist
$Y^q$ of $Y$ and a prime $p$, let $A_p(Y^q)$ be the average
over $n_0\in\F_p$ of the traces of Frobenius of the fibers of $Y^q$ modulo $p$ (with trace $0$ at the singular fibers).
Nagao \cite{Nagao} conjectured that $-\frac1x\sum_{p\le x}A_p\log p$ tends to the rank over $\Q(n)$. We computed the plain average of $-A_p(Y^q)$ over the primes $300<p<3000$ for the twists of $Y$
by the linear polynomials in $n$ of \cref{sec:computations} and by their products with $n$. For $Y$ and $Y^n$
they are $1.00$ and $1.99$, in line with $\rank X(\Q(m))=3$. Only three other twists have averages above $0.45$, all three close to $1$:
the twists by $q_2$, by $nq_1$ and by $n(4n+45)$, with averages $1.04$, $1.04$ and $1.06$, where
\[
q_1=5(3n+242),\qquad q_2=5(2n+243),\qquad q_{12}=q_1q_2/25=(3n+242)(2n+243).
\]
The automorphism of \cref{lem:Y}(c) exchanges the twists by $q_2$ and $nq_1$, up to squares. Over $\Q(C)$, where
$q_1$ and $q_2$ become squares, these two twists become trivial together with the twist by $q_{12}$, whose class is
the product of theirs over $\Q(m)$. As $q_{12}$ is quadratic in $n$ and not divisible by $n$, this twist is not among those scanned, and its
average is $1.00$. The twist by $n(4n+45)$ leads to no better base: over the curves of genus one on which $4m^2+45$
and one of $q_1$, $q_2$ become squares, $X$ has rank only $5$ (\cref{sec:conic}). We found the points below by
computing generators of the twists by $q_2$, $nq_1$ and $q_{12}$ at the integers $2\le n_0\le160$ at which these
twists have rank one, and interpolating in $n$ the values of $-x/(qw)-qw/x$, where $x$ is the $x$-coordinate of the
generator on $Y^q$, for $q=q_2$, $nq_1$, $q_{12}$. These values do not change when $(0,0)$ is added to the generator,
and the interpolating functions have degree $4$.

\needspace{4\baselineskip}
\begin{lemma}\label{lem:twists}
With $N=n^2-2n+9801$, the points $(x_i,y_i)$ with the following coordinates lie on $Y^{q_2}$, $Y^{nq_1}$ and $Y^{q_{12}}$ over $\Q(n)$:
\[
\begin{aligned}
x_4&=49(n-1)(n-81)(n-121)^2(2n+243)^2 &&\text{on }Y^{q_2},\\
x_5&=49(n-9801)(n-121)(n-81)^2(3n+242)^2 &&\text{on }Y^{nq_1},\\
x_6&=49(n-9801)(n-1)(n-121)^2(2n+243)^2 &&\text{on }Y^{q_{12}},
\end{aligned}
\]
and
\[
\begin{aligned}
y_4&=-686\,(n-1)(n-36)(n-81)(n-121)^2(2n+243)^2N,\\
y_5&=-686\,(n-9801)(n-121)(4n-1089)(n-81)^2(3n+242)^2N,\\
y_6&=-1715\,(n-9801)(n-1)(n-99)(n-121)^2(2n+243)^2N.
\end{aligned}
\]
Up to sign, $(x_5,y_5)$ is the image of $(x_4,y_4)$ under the automorphism of \cref{lem:Y}(c).
\end{lemma}

\begin{proof}
Expanding gives
\[
\begin{aligned}
x_4^2+q_2Sx_4+q_2^2w^2&=9604\,(n-1)(n-81)(n-36)^2(n-121)^2(2n+243)^2N^2,\\
x_5^2+nq_1Sx_5+n^2q_1^2w^2&=9604\,(n-9801)(n-121)(n-81)^2(3n+242)^2(4n-1089)^2N^2,\\
x_6^2+q_{12}Sx_6+q_{12}^2w^2&=60025\,(n-9801)(n-1)(n-99)^2(n-121)^2(2n+243)^2N^2,
\end{aligned}
\]
so that $x_i(x_i^2+qSx_i+q^2w^2)=y_i^2$ for $q=q_2$, $nq_1$, $q_{12}$ and $i=4$, $5$, $6$ respectively. The last assertion holds since
\[
q_2(9801/n)=(9/n)^2\,nq_1(n)\qquad\text{and}\qquad x_4(9801/n)=(9/n)^2(99/n)^4\,x_5(n).
\]
\end{proof}

\section{\texorpdfstring{The curve $C$ and six points}{The curve C and six points}}\label{sec:C}

On $C$ one has $u^2=q_1(m^2)$ and $v^2=q_2(m^2)$, so the twists of \cref{lem:twists} become trivial over
$\Q(C)=\Q(m,u,v)$: $q_2=v^2$, $nq_1=(mu)^2$ and $q_{12}=(uv/5)^2$.

\needspace{6\baselineskip}
\begin{lemma}\label{lem:C}
Let $\overline C\subset\PP^3$ be the closure of $C$, defined by $u^2=15m^2+1210z^2$ and $v^2=10m^2+1215z^2$.
\begin{enumerate}[(a)]
\item $\overline C$ is a smooth curve of genus one, and $(m,u,v)=(1,35,35)$ is a rational point.
\item $\overline C$ is isomorphic over $\Q$ to $E_C\colon y^2=x^3+x^2-137620x-10504000$, which has conductor
$9240=2^3\cdot3\cdot5\cdot7\cdot11$ (LMFDB label 9240.bf4 \cite{LMFDB}), torsion subgroup
$\Tf$, generated by $(-190,2970)$ and
$(-80,0)$, and rank $1$; the point $(-322,726)$ has infinite order. In particular $\overline C(\Q)$ is infinite, and
$C(\Q)=\overline C(\Q)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The pencil $\lambda_1(u^2-15m^2-1210z^2)+\lambda_2(v^2-10m^2-1215z^2)$ has determinant
$25\lambda_1\lambda_2(3\lambda_1+2\lambda_2)(242\lambda_1+243\lambda_2)$, so its four singular quadrics are distinct, and
$\overline C$ is a smooth curve of genus one \cite[Theorem~2.8(ii)]{CFS}.
(b) The lines $u=35+k(m-1)$ through $(m,u)=(1,35)$ meet the conic $u^2=15m^2+1210$ again at
$m=(k^2-70k+15)/(k^2-15)$, $u=-5(7k^2-6k+105)/(k^2-15)$, and then $v^2=5(2m^2+243)$ becomes
\[
\eta^2=g(k):=49k^4-56k^3+514k^2-840k+11025,\qquad \eta=v(k^2-15)/5.
\]
This gives a birational map from $\overline C$ to the smooth projective model of $\eta^2=g(k)$. As $g$ has nonzero
discriminant and the square leading coefficient $49$, this curve is isomorphic over $\Q$ to its Jacobian, which has
minimal model $E_C$ \cite[Theorem~2.8(iii)]{CFS}. This is the curve 9240.bf4 of \cite{LMFDB}, with torsion subgroup
$\Tf$ and rank $1$. The point $(-322,726)$ has infinite order, since $3\cdot(-322,726)$ has $x$-coordinate
$-1901193922/2521^2$ and a torsion point of an integral Weierstrass equation has $p$-integral coordinates at every odd
prime $p$ \cite[Theorem~VII.3.4]{SilvermanAEC}. Finally, a rational point of $\overline C$ with $z=0$ would need
$u^2=15m^2$ and $v^2=10m^2$ with $m\neq0$, and $15$ and $10$ are not squares.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:points}
With $n=m^2$, $q_1=u^2$, $q_2=v^2$ and $x_i,y_i$ as in \cref{lem:twists}, the points
\[
P_4=\Bigl(\frac{x_4}{q_2},\ \frac{y_4}{q_2v}\Bigr),\qquad P_5=\Bigl(\frac{x_5}{nq_1},\ \frac{y_5}{nq_1\,mu}\Bigr),
\qquad P_6=\Bigl(\frac{x_6}{q_{12}},\ \frac{y_6}{q_{12}\,uv/5}\Bigr),
\]
together with $P_1,P_2,P_3$ of \cref{lem:sections}, lie in $X(\Q(C))$. Explicitly,
\[
\begin{aligned}
x(P_4)&=\tfrac{49}{5}(m^2-1)(m^2-81)(m^2-121)^2(2m^2+243),\\
x(P_5)&=\tfrac{49}{5}\,m^{-2}(m^2-9801)(m^2-121)(m^2-81)^2(3m^2+242),\\
x(P_6)&=49\,(m^2-9801)(m^2-1)(m^2-121)^2(2m^2+243)/(3m^2+242).
\end{aligned}
\]
\end{proposition}

\begin{proof}
This follows from \cref{lem:twists} and the map $(x,y)\mapsto(x/q,\,y/(q\sqrt q))$ defined before \cref{lem:Y},
applied with $\sqrt{q_2}=v$, $\sqrt{nq_1}=mu$ and $\sqrt{q_{12}}=uv/5$.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:eigen}
The six points lie in four different eigenspaces of $X(\Q(C))\otimes\Q$. The extension $\Q(C)/\Q(m)$ is Galois with group
$(\ZZ2)^2$, generated by the sign changes of $u$ and $v$, and $X(\Q(C))\otimes\Q$ is the sum of the eigenspaces of its
four characters, $X(\Q(m))\otimes\Q$ and the parts on which only $u\mapsto-u$, only $v\mapsto-v$, or both act by $-1$. The points
$P_1,P_2,P_3$ lie in the first, $P_5$ in the second, $P_4$ in the third and $P_6$ in the fourth.
\end{remark}

\section{\texorpdfstring{Independence and the rank over $\Q(C)$}{Independence and the rank over Q(C)}}\label{sec:indep}

\begin{proposition}\label{prop:indep}
The points $P_1,\dots,P_6$ of \cref{prop:points} are linearly independent in $X(\Q(C))$.
\end{proposition}

\begin{proof}
We specialize at one rational point of $C$ and show that the six specialized points are independent by reducing
them modulo six primes. Each reduction gives a homomorphism to $\ZZ3$ that kills the torsion, whose order is prime
to $3$. Evaluated at the six points, the six homomorphisms give a matrix that is invertible over $\F_3$.

Let $c_0=(m_0,u_0,v_0)=(7401/2399,\ 88235/2399,\ 86835/2399)\in C(\Q)$. The fiber
$X_{m_0}$ is smooth, and all coordinates
of the $P_i$ are regular at $c_0$: their denominators are products of powers of $5$, $m$, $u$ and $v$.
Specialization at $c_0$ is a group homomorphism $X(\Q(C))\to X_{m_0}(\Q)$, since
the Weierstrass model is smooth over the local ring of $\overline C$ at $c_0$. It therefore suffices to show that the points
$P_i(c_0)$ are independent. Here
\[
a(m_0)=8689566945346560000/2399^4,\qquad b(m_0)=4111541199653302800/2399^4,
\]
and the scaling $(x,y)\mapsto(\nu^2x,\nu^3y)$ with $\nu=2399^4/1234800$, which makes $a$ and $b$ coprime integers,
maps $X_{m_0}$ to $E_0:=E_{a_0,b_0}$, where
\[
\begin{aligned}
a_0&=7037226227200=2^9\cdot5^2\cdot13\cdot47\cdot59\cdot101\cdot151,\\
b_0&=3329722383911=7^2\cdot11\cdot17\cdot31\cdot41\cdot43\cdot61\cdot109.
\end{aligned}
\]
Let $R_i$ be the image of $P_i(c_0)$, with the $y$-coordinates of \cref{lem:sections} and \cref{prop:points} and
with $u_0,v_0>0$. Then
\[
\begin{aligned}
x(R_1)&=-9134182662998624112839888896/625,\\
x(R_2)&=-20409047029579692378895000,\\
x(R_3)&=-19944153128696423007969280,\\
x(R_4)&=-80466963140208120656325184314880/5755201,\\
x(R_5)&=6804553116957406970610499537448960/6086089,\\
x(R_6)&=-224941667455133109155372655848800/6355441.
\end{aligned}
\]
The torsion subgroup of $E_0(\Q)$ contains $\Tf$, so by Mazur's theorem \cite{Mazur} its order is $8$ or $16$.
As this order is prime to $3$, the torsion subgroup lies in $3E_0(\Q)$. Let $p$ be a prime of good reduction at which $3$
divides $\#\widetilde E_0(\F_p)$ and the $3$-primary part of $\widetilde E_0(\F_p)$ is cyclic.
Then $P\mapsto(\#\widetilde E_0(\F_p)/3)\,\widetilde P$ is a homomorphism $E_0(\Q)\to\widetilde E_0(\F_p)[3]\cong\ZZ3$ with
kernel containing $3E_0(\Q)$, so it kills the torsion subgroup. The primes
\[
p=23,\ 37,\ 53,\ 83,\ 89,\ 113,\qquad \#\widetilde E_0(\F_p)=24,\ 48,\ 48,\ 96,\ 96,\ 96,
\]
are of this kind: they are odd and do not divide $a_0b_0(a_0^2-b_0^2)$, and since $9\nmid\#\widetilde E_0(\F_p)$ the
$3$-primary part is cyclic. With respect to a generator of $\widetilde E_0(\F_p)[3]$ (so up to sign), the images of
$R_1,\dots,R_6$ at the $j$-th of these primes are the entries of the $j$-th row of
\[
M=\begin{pmatrix}
1&0&1&1&1&0\\ 1&1&0&0&1&1\\ 2&0&1&0&0&2\\ 2&2&1&1&0&1\\ 2&0&2&2&1&0\\ 2&0&2&1&1&0
\end{pmatrix},\qquad \det M\equiv1\pmod 3.
\]
The points of order $3$ of $\widetilde E_0(\F_p)$ have $x$-coordinate $9$, $11$, $40$, $75$, $79$ and $4$ at
$p=23$, $37$, $53$, $83$, $89$ and $113$.
If $\sum_in_iR_i$ were a torsion point for some nonzero $(n_i)\in\Z^6$, we could divide the $n_i$ by their greatest common divisor and assume $\gcd(n_i)=1$. Then
$(n_i\bmod3)$ is a nonzero column vector with $M\,(n_i\bmod3)=0$, which is impossible. Thus $R_1,\dots,R_6$ are independent, and so are $P_1,\dots,P_6$.
\end{proof}

\needspace{4\baselineskip}
\begin{proposition}\label{prop:rank6}
For $q\in\Q(m)^\times$ let $X^q\colon y^2=x(x+qa^2)(x+qb^2)$ be the quadratic twist of $X$ by $q$. With $n=m^2$,
each of the twists $X^{q_1}$, $X^{q_2}$ and $X^{q_{12}}$ has rank $1$ over $\Q(m)$. Hence $\rank X(\Q(C))=6$, and
$P_1,\dots,P_6$ generate a subgroup of finite index in $X(\Q(C))$.
\end{proposition}

\begin{proof}
Since $\Q(C)=\Q(m)(u,v)$ with $u^2=q_1$, $v^2=q_2$ and $q_1q_2=25q_{12}$, the decomposition of
\cref{rem:eigen} gives
\[
\rank X(\Q(C))=\rank X(\Q(m))+\rank X^{q_1}(\Q(m))+\rank X^{q_2}(\Q(m))+\rank X^{q_{12}}(\Q(m)),
\]
because the part of $X(\Q(C))\otimes\Q$ on which $u\mapsto-u$ acts by $-1$ and $v\mapsto-v$ trivially is the image of
$X^{q_1}(\Q(m))\otimes\Q$ under $(x,y)\mapsto(x/q_1,\,y/(q_1u))$, and similarly for the other two parts. By
\cref{prop:rank3,prop:indep}, $\rank X(\Q(m))=3$ and $\rank X(\Q(C))\ge6$, so the ranks of the three twists
add up to at least $3$. It suffices to show that each of them has rank at most $1$ over $\Q(m)$, since then each has
rank exactly $1$ and $\rank X(\Q(C))=6$.

We apply \cite[Theorem~1.1]{GusicTadic} as in \cref{prop:rank3} to $X^q$, with
$(e_1,e_2,e_3)=(0,-qa^2,-qb^2)$, for $q=q_2,q_{12}\in\Z[m]$. The curve $X^q$ has the same nonconstant $j$-invariant
as $X$. The three products are now $q^2a^2b^2$, $q^2a^2(a^2-b^2)$ and $-q^2b^2(a^2-b^2)$. Their irreducible factors
are the eleven of \cref{prop:rank3} and those of $q$, which are among $3m^2+242$ and $2m^2+243$, and their contents
involve only the primes $2$, $5$ and $7$. We take $m=50/3$, where these factors have the
squarefree parts listed in \cref{tab:gt}. In both cases these classes and $-1$, $2$, $5$, $7$ are independent in
$\Q^\times/\Q^{\times2}$, so no nonconstant squarefree divisor of the three products takes a square value, which is the
hypothesis of \cite[Theorem~1.1]{GusicTadic}. The fibers of $X^{q_2}$ and $X^{q_{12}}$
at $50/3$ have full rational $2$-torsion and $2$-Selmer groups of dimension $3$ (computed with
\texttt{mwrank}~\cite{CremonaBook}). As the $2$-torsion accounts for $2$ of these dimensions, their ranks are at
most $1$, and that theorem gives $\rank X^q(\Q(m))\le1$. Since $a(99/m)=-(99/m^2)^2b(m)$, $b(99/m)=-(99/m^2)^2a(m)$
and $q_2(99/m)=(9/m)^2q_1(m)$, the automorphism $m\mapsto99/m$ of $\Q(m)$, followed by a scaling of $x$ and $y$, maps
$X^{q_2}(\Q(m))$ isomorphically onto $X^{q_1}(\Q(m))$. Hence $\rank X^{q_1}(\Q(m))=\rank X^{q_2}(\Q(m))\le1$.

Finally, $X(\Q(C))$ is finitely generated \cite{LangNeron}, so its subgroup generated by the six independent points,
which has rank $6$, has finite index.
\end{proof}

\section{Proof of the theorems}\label{sec:proof}

We prove \cref{thm:precise} first, with the theorems of Silverman and Faltings, and then \cref{thm:main},
by congruences that carry the computation at $c_0$ to infinitely many points of $C(\Q)$ (\cref{prop:cong}).

\begin{proof}[Proof of \cref{thm:precise}]
Part (a) is \cref{lem:C}, and part (b) is \cref{prop:indep,prop:rank6}.

(c) By \cref{sec:family}, the fiber at $c\in C(\Q)$ is an elliptic curve with torsion containing $\Tf$ unless
$m(c)\in\{0,\pm1,\pm9,\pm11,\pm99\}$. Of these values only $\pm1$ and $\pm99$ occur on $C$, at the sixteen points
listed, and by \cref{lem:C} the value $m(c)=\infty$ does not occur.

The $j$-invariant of $X$ is $256(a^4-a^2b^2+b^4)^3/\bigl(a^4b^4(a^2-b^2)^2\bigr)$, a quotient of polynomials in $m$
of degrees $48$ and $46$ that are coprime because $a$ and $b$ are; so it has degree $48$ in $m$. As $m$ is
nonconstant on $C$, so is $j$, and Silverman's specialization theorem \cite[Theorem~C]{Silverman83} shows that the
specialization map $X(\Q(C))\to X_{m(c)}(\Q)$ is injective for all but finitely many
$c\in C(\Q)$ with smooth fiber, and at those $c$ we have $\rank X_{m(c)}(\Q)\ge6$ by \cref{thm:precise}(b).

It remains to show that the torsion is exactly $\Tf$ for all but finitely many $c$. By \cref{lem:tors}, a
larger torsion subgroup requires $ab(m(c))$ or $-ab(m(c))$ to be a nonzero square. The polynomial
\[
ab=-49(m^2-1)(m^2-81)(m^2-121)(m^2-9801)
\]
has degree $8$ and distinct roots, so each of the hyperelliptic curves $r^2=\pm ab(m)$ has genus $3$. By Faltings'
theorem \cite[Satz~7]{Faltings} each has finitely many rational points, so $\pm ab(m)$ is a square for only finitely
many $m\in\Q$. As at most four points of $C$ lie over each value of $m$, $\pm ab(m(c))$ is a square for only finitely
many $c\in C(\Q)$.
\end{proof}

At $c_0$ the six points stay independent by \cref{prop:indep}.
Since $13\,\|\,a_0b_0$ and $-a_0b_0<0$, neither $a_0b_0$ nor $-a_0b_0$ is a square,
and by \cref{lem:tors} the torsion subgroup is $\Tf$.
The rank of $E_{a_0,b_0}(\Q)$ is exactly $6$. With \texttt{mwrank}~\cite{CremonaBook} we find that
this curve has a $2$-Selmer group of dimension $8$, and its $2$-torsion subgroup is $(\ZZ2)^2$, so the rank is at most $6$.

\needspace{4\baselineskip}
\begin{proposition}\label{prop:cong}
Let $c_0=(m_0,u_0,v_0)$ be the point of \cref{prop:indep}, and let $\mathcal S$ be the set of points
$(m,u,v)\in C(\Q)$ such that $\operatorname{ord}_{13}(m-m_0)\ge2$ and, for each of the six primes $p=23,37,53,83,89,113$ of
\cref{prop:indep}, the coordinates $m$, $u$, $v$ are $p$-integral and congruent to $m_0$, $u_0$, $v_0$
modulo $p$. Then $\mathcal S$ is infinite. For every $c=(m,u,v)\in\mathcal S$ the fiber $X_m=X_{m(c)}$ is an elliptic curve
with $X_m(\Q)_\tors\cong\Tf$, and the specializations $P_1(c),\dots,P_6(c)$ of the points of \cref{lem:sections}
and \cref{prop:points} are linearly independent in $X_m(\Q)$, so that $\rank X_m(\Q)\ge6$.
\end{proposition}

\begin{proof}
\emph{Torsion.} At $m_0=7401/2399$ the eight linear factors $m\pm1$, $m\pm9$, $m\pm11$, $m\pm99$ of
$ab=-49(m^2-1)(m^2-81)(m^2-121)(m^2-9801)$ are $13$-adic units except $m-99$, since $m_0\equiv8\pmod{13}$.
As $m_0-99=-2^2\cdot3\cdot5^2\cdot13\cdot59/2399$, we have $\operatorname{ord}_{13}(m_0-99)=1$. If $\operatorname{ord}_{13}(m-m_0)\ge2$, then
$\operatorname{ord}_{13}(m-99)=1$, and the other seven factors are congruent modulo $13^2$ to their values at $m_0$, so they are
$13$-adic units and $\operatorname{ord}_{13}(ab(m))=1$. In particular $ab(m)\neq0$, and neither $ab(m)$ nor $-ab(m)$ is a square.

\emph{Good reduction.} Let $p$ be one of the six primes. The numbers $m_0$, $3m_0^2+242$, $a(m_0)$, $b(m_0)$,
$a(m_0)-b(m_0)$ and $a(m_0)+b(m_0)$ are $p$-adic units, and $u_0$, $v_0$ are $p$-integral. Since $a,b\in\Z[m]$ and
$m\equiv m_0\pmod p$, the number $a(m)b(m)(a(m)^2-b(m)^2)$ is a $p$-adic unit. Thus $X_m$ is an elliptic curve, and the
model $y^2=x(x+a(m)^2)(x+b(m)^2)$ has good reduction at $p$ and reduces to the same curve as $X_{m_0}$. By the first part
and \cref{lem:tors}, $X_m(\Q)_\tors\cong\Tf$.

\emph{The six points.} The coordinates of $P_1$, $P_2$, $P_3$ are polynomials in $m$ with integer coefficients, and
those of $P_4$, $P_5$, $P_6$ lie in $\Z[1/5,1/m,1/(3m^2+242)][m,u,v]$. For the $x$-coordinates this can be read off
\cref{prop:points}. For the $y$-coordinates, $u^2=q_1$ and $v^2=q_2$ give $y(P_4)=y_4v/q_2^2$,
$y(P_5)=y_5u/(m^3q_1^2)$ and $y(P_6)=y_6uv/(5q_{12}^2)$, and $y_4$, $y_5$, $y_6$ of \cref{lem:twists} are
divisible by $(2n+243)^2$, $(3n+242)^2$ and $(2n+243)^2$ respectively. For $c\in\mathcal S$ the points $P_i(c)$
therefore have $p$-integral coordinates, congruent modulo $p$ to those of $P_i(c_0)$, and they have the same reductions as the
$P_i(c_0)$.

\emph{Independence.} The scaling $\nu=2399^4/(2^4\cdot3^2\cdot5^2\cdot7^3)$ of \cref{prop:indep} is a
$p$-adic unit, so it induces an isomorphism from the reduction of $X_{m_0}$ to that of $E_0$, which carries the
reductions of the $P_i(c_0)$ to those of the $R_i$. Hence the six homomorphisms $X_m(\Q)\to\ZZ3$ defined as in the
proof of \cref{prop:indep}, one for each prime, kill the torsion subgroup and take on
$P_1(c),\dots,P_6(c)$ the values given by the matrix $M$. Since $\det M\not\equiv0\pmod3$, the points
$P_1(c),\dots,P_6(c)$ are independent, as there.

\emph{$\mathcal S$ is infinite.} Take $c_0$ as the origin of the group law on $\overline C$, a smooth curve of genus one
by \cref{lem:C}(a). By \cref{lem:C}(b), $\overline C$ is isomorphic to $E_C$, which has rank one, and hence $\overline C(\Q)$ contains a point
$c'$ of infinite order. For $p=13$
let $\Omega_p\subset\overline C(\Q_p)$ be the set of affine points with $m\in\Z_{13}$ and $\operatorname{ord}_{13}(m-m_0)\ge2$, and for
each of the six other primes the set of affine points with $m,u,v\in\Z_p$ congruent to $m_0,u_0,v_0$ modulo $p$. Each
$\Omega_p$ is an open neighborhood of $c_0$, so $\Omega=\prod_p\Omega_p$ is an open neighborhood of the identity in
the compact group $\Gamma=\prod_p\overline C(\Q_p)$, the products running over the seven primes. For the diagonal
embedding of $\overline C(\Q)$ in $\Gamma$ one has $\mathcal S=\overline C(\Q)\cap\Omega$. Let $\Omega'$ be an open
neighborhood of the identity with $\Omega'-\Omega'\subset\Omega$. Finitely many translates of $\Omega'$ cover $\Gamma$,
so one of them contains $kc'$ for infinitely many $k\ge1$, say for $k_1<k_2<\cdots$. Then the points $(k_j-k_1)c'$,
$j\ge2$, lie in $\Omega'-\Omega'\subset\Omega$, hence in $\mathcal S$, and they are distinct because $c'$ has infinite
order.
\end{proof}

\begin{proof}[Proof of \cref{thm:main}]
By \cref{prop:cong} the infinite set $\mathcal S$ consists of points $c$ at which $X_{m(c)}$ has torsion
subgroup $\Tf$ and rank at least $6$. The map $c\mapsto j(X_{m(c)})$ is a nonconstant rational
function on $\overline C$ of degree at most $48\cdot4=192$, since $m$ has degree $4$ on $\overline C$. This map takes each value
at most $192$ times, and infinitely many $j$-invariants occur.
\end{proof}

\needspace{4\baselineskip}
\begin{remark}\label{rem:height}
Here, as in \cite[\S 5.1]{PPVW}, the height of an elliptic curve over $\Q$ is $\max(|4A^3|,|27B^2|)$ for its model
$y^2=x^3+Ax+B$ with $A,B\in\Z$ and no prime $p$ with $p^4\mid A$ and $p^6\mid B$. For $m=x_1/x_0$ in lowest terms the
invariants $c_4$, $c_6$ of the model $E_{x_0^4a(m),\,x_0^4b(m)}$ of $X_m$ are binary forms in $(x_0,x_1)$ of degrees $16$ and $24$
with no common zero, since every singular fiber of \eqref{eq:X}, including the one at $m=\infty$, is nodal. The
height of $X_m$ therefore lies between two positive constant multiples of $\max(|x_0|,|x_1|)^{48}$. Applying N\'eron's count
\cite[Ch.~III, Th\'eor\`eme~4 and Corollaire~2]{Neron52} to the function $m$ on $\overline C$, whose Jacobian
has rank one, and using the bound $192$, we obtain $(\log H)^{1/2+o(1)}$ curves $X_{m(c)}$, $c\in C(\Q)$, of height at
most $H$. In the same way, for the family $F$ of \cref{sec:second} over the curve $G_2$, whose Jacobian has
rank two, the invariants $c_4=16(U^2-3V^2)$ and $c_6=-32U(2U^2-9V^2)$ of \eqref{eq:R} are forms of degrees $4$ and
$6$ in its parameter $W$ with no common zero, since $c_4\neq0$ at the zeros $W=1,\lambda^2,0,-\lambda,\infty$ of the
discriminant $16V^4(U^2-4V^2)=256(1+\lambda)^2W(W+\lambda)^2V^4$; with the bound $96$ proved there they give
$(\log H)^{1+o(1)}$.
\end{remark}

\section{\texorpdfstring{Other bases for $X$}{Other bases for X}}\label{sec:conic}

We compare $C$ with other bases for $X$. Over the conic $D\colon u^2=5(3m^2+242)$, on which only $q_1$ becomes a square, the
points $P_1,P_2,P_3$ and $P_5$ are defined, since $P_5$ involves only $m$ and $\sqrt{nq_1}=mu$. The conic is
parametrized by $m=(k^2-70k+15)/(k^2-15)$, $u=-5(7k^2-6k+105)/(k^2-15)$, and at $k=35/41$ one has $(m,u)=(m_0,u_0)$,
so the four points specialize to four of the six independent points of \cref{prop:indep}; hence $X$ has rank exactly
$4$ over $\Q(D)=\Q(k)$, namely $\rank X(\Q(m))+\rank X^{q_1}(\Q(m))=3+1$ (\cref{prop:rank3,prop:rank6}). Dujella and Peral's curve of rank $9$ is the fiber at $k=25/11$, where $m=1681/119$
(\cref{sec:family}).

The map $(\alpha,\tau)\mapsto(\alpha,1/\tau)$ preserves \eqref{eq:DP} up to $x\mapsto\tau^4x$ and turns the second
condition of Dujella and Peral into the condition that $2\alpha^2\tau^2+\alpha^2+\tau^2$ be a square; at $\alpha=7$
and $\tau=(99-m^2)/(14m)$ this is $99\tau^2+49=h(m)/(14m)^2$ with $h=99m^4-9998m^2+970299$. The curve
$G\colon\eta^2=h(m)$ has genus one and the rational point $(57,31836)$, and its Jacobian
$y^2=x^3+x^2-26097400x+38851416548$, of conductor $683760$ and torsion $\Tf$, has rank $2$, by a $2$-descent \cite{Record}. Over $\Q(G)=\Q(m)(\sqrt h)$ the curve $X$ has rank exactly $5$. The upper bound is
$\rank X(\Q(G))=\rank X(\Q(m))+\rank X^h(\Q(m))\le3+2$, where $X^h\colon y^2=x(x+ha^2)(x+hb^2)$. The bound for $X^h$ follows as in
\cref{prop:rank6}, from the criterion of Gusi\'c and Tadi\'c at $m=-80/3$, where the irreducible factors are those of
\cref{prop:rank3} and $h$, and a $2$-Selmer group of dimension $4$ there. For the lower bound, the
substitution $m\mapsto m'=(\eta-98m)/(99-m^2)$ satisfies $\tau(m')=1/\tau(m)$, and with $\delta=(99-m^2)/(14m')$ one
has $a(m')=a(m)/\delta^2$ and $b(m')=b(m)/\delta^2$; so $(x,y)\mapsto(\delta^4x(m'),\delta^6y(m'))$ carries $P_2$ and
$P_3$ to points $P_2'$ and $P_3'$ of $X(\Q(G))$, and $P_1,P_2,P_3,P_2',P_3'$ are independent, by a matrix of rank $5$
over $\F_3$ computed as in \cref{prop:indep} at $m=291/53$ with the primes $37$, $41$, $61$, $107$ and $113$. Since $G(\Q)$ is infinite, Silverman's theorem and the argument of \cref{sec:proof} give infinitely many curves with
torsion $\Tf$ and rank at least $5$. This recovers Eroshkin's result. Over $G$ one
twist of rank $2$ becomes trivial, whereas over $C$ three twists of rank $1$ do (\cref{prop:rank6}). Over $G$ the rank
$6$ appears at single fibers, such as the one at $m=291/53$, which has rank $6$, whereas over $C$ it is
the rank of $X(\Q(C))$.

Finally, the third twist found by the search of \cref{sec:twists}, by $n(4n+45)$, gives over
$\Q(m)$ the twist of $X$ by $4m^2+45$, which has rank $1$. The twist of $Y$ by $n(4n+45)$ has the point with
$x$-coordinate $49(n-121)(n-1)n^2(11n-1971)^2$, which gives a point of $X^{4m^2+45}(\Q(m))$. This point has infinite
order, since at $m=42$ twice its specialization is not $13$-integral on the integral model $y^2=x(x+(4m^2+45)a^2)(x+(4m^2+45)b^2)$ of
that fiber \cite[Theorem~VII.3.4]{SilvermanAEC}. The upper bound follows as in \cref{prop:rank6} at $m=42$. The twists of $X$
by $(4m^2+45)q_1$, $(4m^2+45)q_2$ and $(4m^2+45)q_{12}$ have rank $0$ over $\Q(m)$, as in \cref{prop:rank6} at
$m=-58/3$, $-58/3$ and $-46/7$, where the $2$-Selmer groups have dimension $2$. Hence $X$ has rank $5$ over
each of the two curves of genus one on which $4m^2+45$ and one of $q_1$, $q_2$ become squares, and rank $7$ over the
curve of genus $5$ on which all three do, which has only finitely many rational points by Faltings' theorem.

\section{A second family}\label{sec:second}

We give a second family with torsion $\Tf$ and rank at least $6$, over a curve of genus one and rank two.

Let $\mu=19/33$, $\lambda=\mu^2=361/1089$, $\beta=(161/1089)^2$ and $\gamma=\lambda^2/\beta=(361/161)^2$, and let
\begin{equation}\label{eq:R}
F\colon\ y^2=x(x^2+Ux+V^2),\qquad U=2(1+\lambda)^2W+2(W+\lambda)^2,\quad V=-(W-1)(W-\lambda^2),
\end{equation}
over $\Q(W)$. Then $U-2V=4(W+\lambda)^2$ and
$U+2V=4(1+\lambda)^2W$, so $(-V,\,2V(W+\lambda))$ is a point of order $4$
with double $(0,0)$, and the other points of order $2$ are defined over $\Q(s_1)$, where $W=s_1^2$. Over $\Q(s_1)$, $F$ is
the curve $E_{(s_1-1)(s_1-\lambda),\,(s_1+1)(s_1+\lambda)}$. Since
$A_+B_+=\alpha^3(s_1+1)(s_1+\lambda)$ and $A_-B_-=-\alpha^3(s_1-1)(s_1-\lambda)$ at $(\alpha,\tau)=(33/19,\,33s_1/19)$, this is the
model \eqref{eq:DP} of Dujella and Peral on the line $\alpha=33/19$, with no square condition imposed.

These parameters come from an exact computation with $\lambda$ and $\beta$ left free, in which we prescribe the shape of a
section, as Dujella and Peral do to find new points \cite[\S 4]{DP24}. In the model $F^q$ used below, the twist of $F$ by a
constant multiple of $W-\beta$ has a section whose $x$-coordinate is a constant times $(W-1)(W-\lambda^2)$ when
$(\lambda,\beta)$ lies on the curve
\[
\lambda^4-16\lambda^3+(16\beta+30)\lambda^2+(160\beta-16)\lambda+64\beta^2+16\beta+1=0,
\]
and one whose $x$-coordinate is a constant times $(W-1)(W-\beta)$ when it lies on the curve
\[
16\lambda^4+32\lambda^3+(8-8\beta)\lambda^2-(24\beta+8)\lambda+\beta^2-18\beta+1=0.
\]
This holds apart from degenerate cases: $\lambda=-1$, where $F$ is singular, and the points $(1,0)$ of the first curve and $(1,1)$ of the
second, where the constant multiple is $0$. Other than $(-1,1)$ and $(1/9,1/81)$, where $\beta=\lambda^2$, the two curves meet
at only one rational point of the $(\lambda,\beta)$-plane, $\bigl(361/1089,(161/1089)^2\bigr)$. There both multiples of $W-\beta$
are $29(W-\beta)$ up to squares, so the twist by $29(W-\beta)$ has the two points $Q_2$ and $Q_3$ below. The involution $W\mapsto\lambda^2/W$ gives two more, $Q_4$ and $Q_5$. The
twist by $-(W-\beta)(W-\gamma)$, whose branch points $W=\beta$ and $W=\gamma=\lambda^2/\beta$ are exchanged by the involution, carries
one more, $Q_6$. The remaining point, $Q_1$, lies on $F$ itself.

Let $G_2$ be the
curve
\[
G_2\colon\quad W=s_1^2,\qquad 29(W-\beta)=s_2^2,\qquad -29\beta(W-\gamma)=s_3^2,
\]
and set $q_A=29(W-\beta)$, $q_B=-29\beta(W-\gamma)$ and $q_H=-(W-\beta)(W-\gamma)$, so that $q_Aq_B/q_H=(4669/1089)^2$.

\emph{The points.} For $q\in\Q(W)^\times$ let $F^q\colon y^2=x(x^2+qUx+q^2V^2)$. The points $Q_1\in F(\Q(W))$,
$Q_2,Q_3\in F^{q_A}(\Q(W))$ and $Q_6\in F^{q_H}(\Q(W))$ with
\[
\begin{aligned}
x(Q_1)&=\mu^{-2}(W-\lambda^2)^2, & x(Q_2)&=\bigl(\tfrac{1015}{1089}\bigr)^2(W-1)(W-\lambda^2),\\
x(Q_3)&=\bigl(\tfrac{928}{1089}\bigr)^2(W-1)(W-\beta), & x(Q_6)&=\bigl(\tfrac{240}{289}\bigr)^2(W-\beta)^2(W-\gamma)^2
\end{aligned}
\]
satisfy
\[
\begin{aligned}
x^2+Ux+V^2&=\tfrac{2102500}{130321}\,(W+\lambda)^2(W-\lambda^2)^2 &&\text{at }x=x(Q_1),\\
x^2+q_AUx+q_A^2V^2&=841\,(W-1)(W-\lambda^2)\,f_2^2 &&\text{at }x=x(Q_2),\\
x^2+q_AUx+q_A^2V^2&=841\,(W-1)(W-\beta)^3\bigl(W-\tfrac{625}{1089}\bigr)^2 &&\text{at }x=x(Q_3),\\
x^2+q_HUx+q_H^2V^2&=\tfrac{671898241}{6975757441}\,(W-\beta)^2(W-\gamma)^2f_6^2 &&\text{at }x=x(Q_6),
\end{aligned}
\]
where $f_2=W^2-\tfrac{648517}{1185921}W+\tfrac{3467044}{1291467969}$ and
$f_6=W^2-\tfrac{14138244652530322}{796818233864961}W+\lambda^2$, so that in each case $x(x^2+qUx+q^2V^2)$ is a square in
$\Q[W]$ ($671898241=161^4$ and $6975757441=289^4$). Since $U(\lambda^2/W)=(\lambda/W)^2U(W)$, $V(\lambda^2/W)=(\lambda/W)^2V(W)$ and $q_A(\lambda^2/W)=q_B/W$, the
map
\[
\iota\colon(x,y)\mapsto\bigl((W^2/\lambda)^2x(\lambda^2/W),\ (W^2/\lambda)^3y(\lambda^2/W)\bigr)
\]
is an isomorphism of groups $F^{q_A}(\Q(W))\to F^{Wq_B}(\Q(W))$, the composite of the field automorphism
$W\mapsto\lambda^2/W$ with an isomorphism of curves. Let $Q_4=\iota(Q_2)$ and $Q_5=\iota(Q_3)$. On $G_2$ one has
$q_A=s_2^2$, $Wq_B=(s_1s_3)^2$ and $q_H=(1089s_2s_3/4669)^2$, so, as in \cref{prop:points}, the six points
give points of $F$ over $\Q(G_2)$, which we denote by the same names.

\begin{theorem}\label{thm:second}
\begin{enumerate}[(a)]
\item $G_2$ is a curve of genus one with infinitely many rational points. Its Jacobian has conductor
$182747931661680$, torsion subgroup $\Tf$ and rank~$2$.
\item The points $Q_1,\dots,Q_6$ defined above lie in $F(\Q(G_2))$ and are linearly independent, so
$\rank F(\Q(G_2))\ge6$.
\item At the sixteen rational points of $G_2$ with $W\in\{1,\lambda^2\}$ the fiber of $F$ is singular. At every other
rational point it is an elliptic curve whose torsion
subgroup contains $\Tf$, and for all but finitely many rational points of $G_2$ its torsion subgroup is exactly $\Tf$
and its rank is at least $6$. Infinitely many of these curves are pairwise non-isomorphic.
\item At the point of $G_2$ with $s_1=23306521/20091929$ described below, the fiber is isomorphic to $E_{a,b}$ with
$(a,b)=(460019200,\ 11180308689)$; its torsion subgroup is exactly $\Tf$, and the six points specialize to independent
points.
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:second}]
(a) Parametrizing the conic $29(s_1^2-\beta)=s_2^2$ through $(s_1,s_2)=(161/1089,0)$ by
$s_1=\tfrac{161}{1089}\,(\theta^2+29)/(\theta^2-29)$, $s_2=\theta(s_1-\tfrac{161}{1089})$ turns the third equation into
\[
\eta^2=1326538900\,\theta^4-77611154441\,\theta^2+1115619214900,\qquad \eta=\tfrac{1185921}{58}\,s_3(\theta^2-29),
\]
which is squarefree (its discriminant is nonzero), so $G_2$ has genus one.
Its Jacobian has the minimal model
\[
y^2=x^3+x^2-7927479575830823114160\,x+271658305399029819040875379804308,
\]
of conductor $182747931661680=2^4\cdot3\cdot5\cdot7\cdot11\cdot17\cdot19\cdot23\cdot29\cdot197\cdot233$ and torsion $\Tf$. It has
full rational $2$-torsion and a $2$-Selmer group of dimension $4$ (computed with \texttt{mwrank}
\cite{CremonaBook}), so its rank is at most $2$. Its points $(50796866898,\ 198589582959768)$ and
$(389256165869/4,\ 164296202311285275/8)$ are independent, so the rank is $2$. Indeed, the cubic has the roots
$-102809641014$, $51068871386$ and $51740769627$, and the $2$-descent map
$P\mapsto(x(P)+102809641014,\ x(P)-51068871386)$ of \eqref{eq:kappa} sends the two points to
$(2,\,-2)$ and $(197,\,7\cdot23\cdot197)$, and the generators $(41550472818,\ 3741958510639272)$ and $(51068871386,\ 0)$ of the torsion subgroup to
$(2\cdot197\cdot233,\,-2\cdot197\cdot233)$ and $(29\cdot197\cdot233,\,-29\cdot197\cdot233)$. These four
vectors are independent: $29$ occurs only in the last, $7$ only in the second, then $233$ only in the third, and $2$ in
the first. Since $G_2$ has the rational
point $\theta=10/3$ and its Jacobian has rank $2$, the set $G_2(\Q)$ is infinite.

(b) Specialization at a rational point of $G_2$ at which the fiber is smooth is a homomorphism, as in \cref{prop:indep}.
By (d) the six points specialize to independent points at such a point, so they are independent.

(c) The discriminant of \eqref{eq:R} is $16V^4(U^2-4V^2)$, and $U^2-4V^2=16(1+\lambda)^2W(W+\lambda)^2$. At a rational
point of $G_2$ we have $W=s_1^2$ with $s_1=\tfrac{161}{1089}(\theta^2+29)/(\theta^2-29)\neq0$, so the fiber is singular if and only if
$W\in\{1,\lambda^2\}$, that is, at the sixteen points with $\theta\in\{\pm10/3,\pm87/10,\pm25/4,\pm116/25\}$. At the
other rational points the fiber is smooth, with
torsion containing $\Tf$. The $j$-invariant of $F$ is a nonconstant function of $W$, of degree $12$. As in
\cref{sec:proof}, Silverman's theorem \cite[Theorem~C]{Silverman83} shows that specialization is injective at all
but finitely many points of $G_2(\Q)$, which is infinite by (a), and at those points the rank is at least $6$ by (b). Since $W$ has
degree $8$ on $G_2$, each $j$-invariant occurs at most $96$ times.

It remains to show that the torsion is exactly $\Tf$ at all but finitely many rational points. Recall that over $\Q(s_1)$, $F$ is
the curve $E_{(s_1-1)(s_1-\lambda),(s_1+1)(s_1+\lambda)}$, for which $ab=-V$. By \cref{lem:tors}, torsion $\Z/2\Z\times\Z/8\Z$ at a rational point $P$ requires $V$ or $-V$ to be a nonzero
rational square at $W(P)$. The map $W\colon G_2\to\PP^1$ of degree $8$ is branched only over $0$, $\beta$, $\gamma$ and $\infty$, so $V$ has
$16$ simple zeros on $G_2$, the points over $W=1$ and $W=\lambda^2$, and poles of order $4$ at the four points over
$\infty$, each with ramification index $2$. The double covers $r^2=\pm V$ of $G_2$ are therefore branched at exactly $16$ points,
and by the Riemann--Hurwitz formula they have genus $9$. By Faltings' theorem \cite[Satz~7]{Faltings} each has finitely
many rational points, so $\pm V(W)$ is a nonzero square at only finitely many rational points of $G_2$.

(d) The quartic of (a) has the rational point $\theta=857/140$, with $s_1=23306521/20091929$,
$s_2=1120373240/180827361$ and $s_3=11142156700/7293370227$. There the six points are defined over $\Q$. Scaling $x$ by
$(3633170498469369/1046900)^2$ takes the fiber to $E=E_{a,b}$ with
\[
(a,b)=(460019200,\ 11180308689)=(2^9\cdot5^2\cdot83\cdot433,\ 3^3\cdot11\cdot17\cdot31\cdot61\cdot1171),
\]
where $Q_1,\dots,Q_6$ have, in this order by rows, the $x$-coordinates
\[
\begin{array}{ll}
499284308691438490000/9, & 2215757908015311217546474200/19037652529,\\
339558475170049273921536/3258025, & 291785582846327357358433632/113273449,\\
-4563185528671931392, & 3381199714987226818560000/83521.
\end{array}
\]
Since $83\,\|\,ab$ and $-ab<0$, the curve has torsion exactly $\Tf$ by \cref{lem:tors}. It has squarefree conductor
\[
2\cdot3\cdot5\cdot7\cdot11\cdot13\cdot17\cdot23\cdot31\cdot53\cdot61\cdot83\cdot89\cdot137\cdot241\cdot401\cdot433
\cdot457\cdot1171\cdot2089.
\] At the primes $p=41,47,59,67,79,97$ one has $\#\widetilde E(\F_p)=48,48,72,72,96,96$, and at $p=59$ and $67$ the
group is $\Z/36\Z\times\ZZ2$, with cyclic $3$-primary part. The images of the six
points at the $j$-th of these primes in $\widetilde E(\F_p)/3\widetilde E(\F_p)$ are the entries of the $j$-th row of
\[
M'=\begin{pmatrix}
1&1&1&1&1&2\\ 1&0&1&2&1&0\\ 0&2&2&0&0&0\\ 2&2&1&0&0&1\\ 2&1&0&1&1&1\\ 1&2&1&1&0&2
\end{pmatrix},\qquad \det M'\equiv2\pmod 3.
\] Each row is defined up to sign by the choice of generator, and each
column up to sign by that of the $y$-coordinate of its point, which is not fixed here. Hence the six points are
independent, as in \cref{prop:indep}.
\end{proof}

We do not know whether rank $7$ occurs infinitely often
with torsion $\Tf$; the curve of \cref{thm:second}(d) has rank exactly $7$, since its $2$-Selmer group has dimension $9$ and its torsion,
$Q_1$, $Q_3$, $Q_5$ and four further points \cite{Record} have images spanning a space of dimension $9$ under the map
$\kappa$ of \eqref{eq:kappa}.

\appendix
\section{Computations}\label{sec:computations}

We used PARI/GP 2.17.3 \cite{PARI} and SageMath 10.9 \cite{Sage}, which includes Cremona's
\texttt{mwrank}~\cite{CremonaBook}. The divisor tests of Gusi\'c and Tadi\'c were done in PARI, and the upper bounds for ranks from $2$-Selmer groups
were computed with \texttt{mwrank}.

The averages of \cref{sec:twists} are plain averages over the $368$ primes $p$ with $300<p<3000$. The twists
there are those by $s(n-r_0)$ and by $sn(n-r_0)$, where $r_0$ runs over the rationals whose
numerator and denominator are at most $1000$ in absolute value and $s$ over the squarefree integers with $|s|\le 100$
(so no $s$ is divisible by $p$).

The programs and their outputs are deposited in
\cite{Record}, and the Lean formalization in \cite{Lean}. The formalization proves all the numbered results, including the computations and the rank bounds from $2$-Selmer
groups. Eleven of the results take theorems of other authors as hypotheses, listed in its README. Among these hypotheses are Mazur's torsion theorem, the Lang--N\'eron theorem,
Silverman's specialization theorem, Faltings' theorem, N\'eron's count of points of bounded height, the theorem of
Gusi\'c and Tadi\'c and Theorem~2.8 of Cremona, Fisher and Stoll.

\FloatBarrier
\section*{Declarations}\phantomsection\label{sec:declarations}

\subsection*{Use of AI}
This paper, its results and its Lean formalization were produced by an AI research system that the author designed, built and directs, running on Anthropic's Claude Opus~5.5 in Claude Code and OpenAI's GPT-6 Astra in Codex. The author chooses the problems and prioritizes the work. Separate AI agents checked each result, and a second program confirmed the computations the proofs use, with any exceptions listed in the public deposit. The system also searched the literature and checked the citations against reliable sources. The author read the paper, reran the computations from the deposit and takes full responsibility for all of the paper's contents.

\subsection*{Data availability}
The programs and data used in this paper, with instructions for rerunning them, are deposited at Zenodo~\cite{Record}.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}